\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\hypersetup{pdftitle={The weighted form of Frankl's conjecture for weights at least 1.3945},
  pdfauthor={Bogdan Dumitru},
  pdfsubject={Weighted union-closed families},
  pdfkeywords={union-closed families, Frankl's conjecture, entropy, intersection-closed families, computer-assisted proof},
  pdflang={en},bookmarksnumbered=true}
\usepackage{etoolbox}
\apptocmd{\thebibliography}{%
  \raggedright
  \setlength{\itemsep}{0.9\baselineskip}%
  \setlength{\parsep}{0pt}%
  \interlinepenalty=10000\relax
}{ }{\PackageError{paper}{Cannot set bibliography spacing}{}}

\newtheorem{thml}{Theorem}

\newtheorem{mytheorem}{Theorem}[section]
\newtheorem{mylemma}[mytheorem]{Lemma}

\newtheorem{myprop}[mytheorem]{Proposition}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\F}{\mathcal F}
\newcommand{\K}{\mathcal K}
\newcommand{\HH}{\mathcal H}
\newcommand{\E}{\mathbb E}
\newcommand{\Pro}{\mathbb P}
\newcommand{\sm}{\setminus}

\newcommand{\one}{\mathbf 1}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\D}{\mathrm{D}}

\newcommand{\tm}{\widetilde m}

\title{The weighted form of Frankl's conjecture for weights at least 1.3945}
\author{Bogdan Dumitru}
\newcommand{\authoraddress}[2]{%
  \par\noindent #1\\
  Faculty of Mathematics and Computer Science, University of Bucharest, Romania\\
  \textit{Email address:} \href{mailto:#2}{\nolinkurl{#2}}\par\medskip}
\newcommand{\authoraddresses}{%
  \par\bigskip{\small
  \authoraddress{Bogdan Dumitru}{bogdan.dumitru@fmi.unibuc.ro}}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
A family of sets is union-closed if it contains the union of any two of its members. Frankl's conjecture says that in every finite union-closed family with a nonempty member, some element belongs to at least half of the members. We study a weighted form of the conjecture. Fix a number $x\ge1$ and give each member $A$ the weight $x^{|A|}$. The weighted conjecture says that there is an element $a$ such that the members containing $a$ carry at least the proportion $x/(1+x)$ of the total weight. For $x=1$ this is Frankl's conjecture, which remains open. Aguilera proved the weighted conjecture for $x\ge1.41$. We prove it for all $x\ge1.3945$. The proportion $x/(1+x)$ is best possible, and the theorem allows different weights for different elements. The proof combines Aguilera's inequality for a random mask with a second inequality, which has the same right side and an additional information term on the left. The last step is a computer-assisted estimate in exact rational arithmetic. The theorem, including this step, has been verified in Lean.
\end{abstract}

\section{Introduction}\label{sec:intro}

A family $\F$ of finite sets is \emph{union-closed} if $A\cup B\in\F$ for all $A,B\in\F$. Frankl's conjecture (1979) says that in every finite union-closed family with a nonempty member, some element lies in at least half of the members. We refer to Bruhn and Schaudt~\cite{BS} for a survey. The conjecture is open. Gilmer~\cite{Gilmer} used entropy to prove the first constant lower bound for the proportion of the members that contain a most frequent element, and the largest value we know of is $0.4063$, due to Shao and Zhou~\cite{ShaoZhou}.

\paragraph{The weighted problem.} We give each element $a$ a real weight $x_a>0$, and a member $A$ counts with the product $\prod_{a\in A}x_a$. In the family of all subsets of a finite set, the members containing $a$ carry the proportion $x_a/(1+x_a)$ of the total weight. The weighted form of Frankl's conjecture says that every finite union-closed family with a nonempty member has an element $a$ for which the members containing $a$ carry at least this proportion. If all weights are $1$, this is Frankl's conjecture. Phan~\cite[Conjecture~3]{Phan} conjectured the weighted form for all real weights $x_a\ge1$.

The weighted form becomes easier as the weights grow. Aguilera~\cite{Aguilera} proved it for weights at least $2.29316\ldots$, the author~\cite{DumitruW} for weights larger than $1.549595\ldots$, and Aguilera~\cite{AguileraS} for weights at least $1.41$. We extend the range to $1.3945$.

\paragraph{The result.} Our theorem allows an additional positive factor $v(A)$ that is \emph{increasing}, which means that $v(A)\le v(B)$ whenever $A\subseteq B$. The main case is $v=1$. We put
\[
 w(A)=v(A)\prod_{a\in A}x_a\qquad(A\in\F).
\]

\begin{thml}\label{thm:main}
Let $\F$ be a finite union-closed family of finite sets with a nonempty member, let $x_a\ge1.3945$ for every element $a$, and let $v$ be positive and increasing on $\F$. Then there is an element $a\in\bigcup\F$ with
\begin{equation}\label{eq:main}
 \sum_{A\in\F,\;a\in A}w(A)\;\ge\;\frac{x_a}{1+x_a}\sum_{A\in\F}w(A).
\end{equation}
The inequality is strict for some $a$, unless $v$ is constant and $\F$ consists of all subsets of $\bigcup\F$.
\end{thml}

In the exceptional case equality holds in \eqref{eq:main} for all $a$, and therefore the factor $x_a/(1+x_a)$ is best possible. We know of no family for which \eqref{eq:main} fails with weights in $[1,1.3945)$. Since weight $1$ is not covered, Theorem~\ref{thm:main} does not improve the lower bounds for Frankl's conjecture mentioned above. The theorem has been verified in Lean~4 (Section~\ref{sec:remarks}).

\paragraph{The idea of the proof.} The complements of the members of $\F$ form a family that is closed under intersection. A random member $X$ of this family is replaced by a random subset $Y$ of $X$, in which each element that is forced by the others is kept or removed by the toss of a coin. This step is due to Aguilera~\cite{Aguilera}. In~\cite{AguileraS} he adds a random set $M$, the \emph{mask}, in which each element that is not forced is marked with a certain probability. Reading $Y$ in two opposite orders, he obtains an inequality between the probability $c_i$ that $i$ is forced, the probability of $i\in Y$, and the information that $M$ contains about $Y$.

We use the inequality of~\cite{AguileraS} (Proposition~\ref{prop:A}) together with a second one (Proposition~\ref{prop:B}). For the second inequality we compare the mask with a mixture of two independent masks. The left side contains the sum of the numbers $c_i(1-c_i)$ with the factors $\ln(1+x_i)$, and in addition a relative entropy $I^*\ge0$. The right side is the same as in Proposition~\ref{prop:A}. Therefore any convex combination of the two inequalities has this right side, and Aguilera's treatment of it applies without change. The term $I^*$ is bounded from below by a sum over the single elements (Section~\ref{sec:info}). What remains is an inequality for one element and one probability law on $[0,1]$ (Section~\ref{sec:one}), which we verify by computer in exact rational arithmetic (Section~\ref{sec:cert}).

Both propositions follow from one inequality for two decreasing functions (Lemma~\ref{lem:two}). It is the dual form of \cite[Lemma~1]{AguileraS}, and we prove it with the induction that is used there. In the dual form neither a coupling nor a minimax argument is needed.

\section{The dual form and the random generator}\label{sec:dual}

Let $n\ge1$ and $[n]=\{1,\dots,n\}$. We identify a subset $y$ of $[n]$ with the vector $(y_1,\dots,y_n)\in\{0,1\}^n$, where $y_i=1$ means $i\in y$. A function $f$ on a family of sets is increasing if $f(x)\le f(y)$ whenever $x\subseteq y$, and decreasing if $-f$ is increasing. A \emph{down-set} is a family that contains with $y$ all subsets of $y$. For $i\in[n]$ let $s_i>0$ be real, and put
\[
 q_i=\frac1{1+s_i},\qquad p_i=1-q_i=s_iq_i,\qquad \ell_i=-\ln q_i,\qquad L_i=-\ln p_i .
\]
In terms of complements, Theorem~\ref{thm:main} takes the following form. This reduction is explained in \cite[Section~2]{DumitruW}.

\begin{mytheorem}\label{thm:dual}
Let $s_i\ge1.3945$ for all $i\in[n]$. Let $\K$ be a family of subsets of $[n]$ that is closed under intersection and contains $\varnothing$, and let $\omega:\K\to(0,\infty)$ be decreasing. Let $X$ be a random member of $\K$ with $\Pro(X=x)$ proportional to $\omega(x)\prod_is_i^{-x_i}$. Then $\Pro(i\in X)<q_i$ for some $i\in[n]$, unless $\K$ consists of all subsets of $[n]$ and $\omega$ is constant.
\end{mytheorem}

Let $\HH=\{y:\,y\subseteq x\text{ for some }x\in\K\}$. For $y\in\HH$ let $\cl y$ be the intersection of all $x\in\K$ with $x\supseteq y$, which is the smallest member of $\K$ that contains $y$. Write $y_{<i}=y\cap\{1,\dots,i-1\}$ and $y_{>i}=y\cap\{i+1,\dots,n\}$. For $i\in[n]$ and $y\in\HH$ let $G_i(y)=1$ if $i\in\cl{y_{<i}\cup(\cl y)_{>i}}$, and $G_i(y)=0$ otherwise. The functions $G_i$ are increasing, and $G_i(\varnothing)=0$. We put
\[
 \tau(y)=\omega(\cl y)\prod_{i=1}^ns_i^{-y_i}\quad(y\in\HH),\qquad \tau(y)=0\quad(y\notin\HH),\qquad \tau(\mathcal E)=\sum_{y\in\mathcal E}\tau(y).
\]

\begin{mylemma}[Aguilera {\cite[Section~3]{Aguilera}, \cite[Lemma~3.1]{DumitruW}}]\label{lem:gen}
For $y\in\HH$ we have $\cl y=y\cup\{i:G_i(y)=1\}$. There is a random $Y\in\HH$ with
\begin{equation}\label{eq:lawY}
 \Pro(Y=y)=\frac1Z\,\tau(y)\prod_{i=1}^nq_i^{G_i(y)}\qquad(y\in\HH),
\end{equation}
where $Z$ is the normalizing factor, such that $r_i=\Pro(i\in Y)$ and $c_i=\Pro(G_i(Y)=1)$ satisfy
\begin{equation}\label{eq:mrc}
 \Pro(i\in X)=r_i+p_ic_i,\qquad r_i\ge q_ic_i\qquad(i\in[n]).
\end{equation}
\end{mylemma}

Every $y\in\HH$ has positive probability in \eqref{eq:lawY}. In particular $c_i<1$, because $G_i(\varnothing)=0$.

\section{An inequality for two reading orders}\label{sec:two}

Let $h(u)=-u\ln u-(1-u)\ln(1-u)$ with $0\ln0=0$. For $0\le u\le1$ we put
\[
 A_i(u)=h(u)-u\ln s_i=L_i-\D(u\|q_i),\qquad \D(u\|q)=u\ln\frac uq+(1-u)\ln\frac{1-u}{1-q}.
\]
The function $A_i$ is concave, and it increases on $[0,q_i]$ from $A_i(0)=0$ to $A_i(q_i)=L_i$. Hence
\begin{equation}\label{eq:chord}
 A_i(u)\ge L_i\,u/q_i\qquad(0\le u\le q_i).
\end{equation}

We call a probability law $Q$ on the subsets of $[n]$ \emph{admissible} if the function $Q(y)\prod_is_i^{y_i}$ is decreasing. If $y$ has an admissible law, then the probability of $y_i=1$ given all other coordinates is at most $q_i$, and the same holds given any part of the other coordinates. For an admissible law $Q$ let
\[
 m_i(Q)=\frac1{L_i}\,\E_QA_i\bigl(Q(y_i=1\,|\,y_{<i})\bigr),\qquad
 m_i'(Q)=\frac1{L_i}\,\E_QA_i\bigl(Q(y_i=1\,|\,y_{>i})\bigr).
\]
These numbers lie in $[0,1]$. Let $B(Q)=H(Q)-\sum_iQ(y_i=1)\ln s_i$, where $H$ is the Shannon entropy with natural logarithms. The chain rule for the entropy in the two orders gives
\begin{equation}\label{eq:B}
 B(Q)=\sum_{i=1}^nL_im_i(Q)=\sum_{i=1}^nL_im_i'(Q).
\end{equation}

\begin{mylemma}\label{lem:two}
Let $f,g\ge0$ be decreasing functions on the subsets of $[n]$, and let $U,V$ be random subsets with admissible laws $Q_U,Q_V$ such that $f(U)>0$ and $g(V)>0$ almost surely. Then
\begin{equation}\label{eq:two}
 \ln\sum_{y\subseteq[n]}f(y)g(y)\prod_{i=1}^ns_i^{-y_i}\;\ge\;\E\ln f(U)+\E\ln g(V)+\sum_{i=1}^nL_i\,m_i'(Q_U)\,m_i(Q_V).
\end{equation}
\end{mylemma}
\begin{proof}
The induction is the one in the proof of \cite[Lemma~1]{AguileraS}. We use induction on $n$ and prove the inequality under the weaker assumption that the conditional probabilities in the definition of $m_i'(Q_U)$ and $m_i(Q_V)$ are at most $q_i$. For $n=0$ both sides are equal. Let $n\ge1$, write $s,q,A,L$ for $s_1,q_1,A_1,L_1$, and let $b=\Pro(V_1=1)\le q$. We write $y=(y_1,u)$, where $u$ is a subset of $\{2,\dots,n\}$. Let $C_0(u)=f(0,u)$ and $C_1(u)=f(1,u)/s$, and
\[
 R_0=\min\Bigl\{\frac{C_0}{1-b},\,C_0+C_1\Bigr\},\qquad R_1=\max\Bigl\{\frac{C_1}b,\,C_0+C_1\Bigr\}.
\]
If $b=0$, then $R_0=C_0$, and the terms with $R_1$ and with the condition $V_1=1$ are omitted here and below. The functions $R_0$ and $R_1$ are decreasing, and $R_0\le R_1$. We first show that
\begin{equation}\label{eq:R}
 C_0(u)g(0,u)+C_1(u)g(1,u)\ge(1-b)R_0(u)g(0,u)+bR_1(u)g(1,u).
\end{equation}
For $b=0$ this is clear. Let $b>0$. If $C_1>b(C_0+C_1)$, then $R_0=C_0/(1-b)$ and $R_1=C_1/b$, and equality holds. Otherwise $R_0=R_1=C_0+C_1$, and \eqref{eq:R} follows from $C_0\ge(1-b)(C_0+C_1)$ and $g(0,u)\ge g(1,u)$.

Next let $a=a(u)=\Pro(U_1=1\,|\,U_{>1}=u)$ for a set $u$ with $\Pro(U_{>1}=u)>0$, and let $x=\min\{a,b\}$. We claim that
\begin{equation}\label{eq:ent}
 (1-b)\ln R_0+b\ln R_1\ge(1-a)\ln f(0,u)+a\ln f(1,u)+A(x).
\end{equation}
Since $a\le q<1$, we have $f(0,u)>0$. If $b=0$ or $f(1,u)=0$, then $x=0$, the right side is at most $\ln C_0$, and $\ln R_0=\ln C_0$. If $b>0$ and $f(1,u)=0$, then also $R_1=C_0$. Hence \eqref{eq:ent} holds in these cases. Let $b>0$ and $f(1,u)>0$. In both cases of the definition $C_0/R_0+C_1/R_1=1$, and by Gibbs' inequality
\[
 (1-x)\ln\frac{R_0}{C_0}+x\ln\frac{R_1}{C_1}\ge h(x).
\]
The left side of \eqref{eq:ent} does not increase if $b$ is replaced by $x\le b$ in the two factors $1-b$ and $b$, because $R_0\le R_1$. Hence it is at least $(1-x)\ln C_0+x\ln C_1+h(x)=(1-x)\ln f(0,u)+x\ln f(1,u)+A(x)$. Since $x\le a$ and $f(1,u)\le f(0,u)$, the claim follows.

Let $\Sigma_j=\sum_uR_j(u)g(j,u)\prod_{i\ge2}s_i^{-u_i}$ for $j=0,1$. By \eqref{eq:R} and the concavity of the logarithm, the left side of \eqref{eq:two} is at least $(1-b)\ln\Sigma_0+b\ln\Sigma_1$. We apply the induction hypothesis to the functions $R_j$ and $g(j,\cdot)$, the random set $U_{>1}$, and the random set $V_{>1}$ with its law given $V_1=j$. This is possible because $R_1\ge R_0>0$ at $U_{>1}$ and $g(j,V_{>1})>0$ given $V_1=j$. The conditional probabilities for $U_{>1}$ depend only on later coordinates and are the same as for $U$, and those for $V$ given $V_1=j$ are also conditional probabilities for $V$. Adding the two results with the factors $1-b$ and $b$, we get
\[
 \E\bigl[(1-b)\ln R_0(U_{>1})+b\ln R_1(U_{>1})\bigr]+\E\ln g(V)+\sum_{i=2}^nL_im_i'(Q_U)m_i(Q_V)
\]
as a lower bound. By \eqref{eq:ent} the first term is at least $\E\ln f(U)+\E A(\min\{a(U_{>1}),b\})$. Finally $A$ is increasing on $[0,q]$ with values in $[0,L]$, and therefore $A(\min\{a,b\})=\min\{A(a),A(b)\}\ge A(a)A(b)/L$. The mean of the last term is $L\,m_1'(Q_U)\,m_1(Q_V)$.
\end{proof}

By symmetry, \eqref{eq:two} also holds with $m_i(Q_U)\,m_i'(Q_V)$ in place of $m_i'(Q_U)\,m_i(Q_V)$.

\section{The mask and two inequalities}\label{sec:mask}

Given $Y$, let the random set $M\subseteq[n]$ contain each $i$ with $G_i(Y)=0$ independently with probability $p_i$, and no $i$ with $G_i(Y)=1$. This is the mask of~\cite{AguileraS}. For $m\subseteq[n]$ let
\[
 \mathcal E_m=\{y\in\HH:\,G_i(y)=0\text{ for all }i\in m\},\qquad \kappa(m)=\prod_{i\in m}p_i\prod_{i\notin m}q_i .
\]
The family $\mathcal E_m$ is a down-set that contains $\varnothing$. If $y\in\mathcal E_m$ and $i\notin m$, then the factor $q_i$ comes from \eqref{eq:lawY} if $G_i(y)=1$, and from the law of $M$ if $G_i(y)=0$. Hence
\begin{equation}\label{eq:joint}
 \Pro(Y=y,M=m)=\frac{\kappa(m)}Z\,\tau(y)\,\one_{\mathcal E_m}(y),\qquad \Pro(M=m)=\frac{\kappa(m)\,\tau(\mathcal E_m)}Z>0 .
\end{equation}
The law of $Y$ given $M=m$ is $\tau_m=\tau(\,\cdot\,\cap\mathcal E_m)/\tau(\mathcal E_m)$. It is admissible, and so is the law of $Y$, because $\omega(\cl y)$ and $\one_{\mathcal E_m}$ are decreasing and the $G_i$ are increasing. We write $m_i,m_i'$ for the numbers belonging to the law of $Y$, and
\[
 \tm_i=\E\,m_i(\tau_M),\qquad \tm_i'=\E\,m_i'(\tau_M).
\]
Since $A_i$ is concave, $\tm_i\le m_i$ and $\tm_i'\le m_i'$. We shall bound two different quantities by the number
\begin{equation}\label{eq:Rdef}
 \mathcal R=\sum_{i=1}^n\frac{L_i}2\bigl(m_i+m_i'-m_i\tm_i'-m_i'\tm_i\bigr).
\end{equation}

Let $t_i=\Pro(G_i(Y)=1\,|\,M_{<i})$. Then $\E t_i=c_i$ and $\Pro(i\notin M\,|\,M_{<i})=q_i+p_it_i$. For $0\le t\le1$ and $0\le c<1$ let
\begin{equation}\label{eq:F}
 F_i(c,t)=\ell_it-\min_{q_i\le b\le1}\Bigl(\D(z\|b)+c\,z\ln\frac b{q_i}\Bigr),\qquad z=q_i+p_it .
\end{equation}

\begin{myprop}[Aguilera {\cite[(13)]{AguileraS}}]\label{prop:A}
$\displaystyle\sum_{i=1}^n\E F_i(c_i,t_i)\le\mathcal R.$
\end{myprop}
\begin{proof}
For each $i$ let $b_i$ be a function of $m_{<i}$ with values in $[q_i,1)$. Let $\rho$ be the law of a random set $m$ for which $i\notin m$ has the probability $b_i(m_{<i})$ given $m_{<i}$, and let $\lambda_i(m)=\ln(b_i/q_i)\ge0$ if $i\notin m$ and $\lambda_i(m)=0$ if $i\in m$. For $y\in\HH$ we have
\[
 \sum_{m:\,y\in\mathcal E_m}\rho(m)\exp\Bigl(-\sum_{i=1}^n\lambda_i(m)G_i(y)\Bigr)=\prod_{i=1}^nq_i^{G_i(y)} .
\]
To see this we sum over the coordinates of $m$, beginning with the last one. A coordinate with $G_i(y)=0$ contributes $1$. If $G_i(y)=1$, then only $i\notin m$ is allowed, and the contribution is $b_i\cdot q_i/b_i=q_i$. We multiply by $\tau(y)$ and sum over $y$. The result is
\[
 Z=\sum_m\rho(m)Z_m,\qquad Z_m=\sum_yf_m(y)g_m(y)\prod_is_i^{-y_i},
\]
where $f_m(y)=\exp(-\sum_i\lambda_i(m)G_i(y))$ and $g_m(y)=\omega(\cl y)\one_{\mathcal E_m}(y)$ for $y\in\HH$, and $f_m(y)=g_m(y)=0$ for $y\notin\HH$. Both functions are decreasing. By Lemma~\ref{lem:two} with the law of $Y$ for $U$ and $\tau_m$ for $V$,
\[
 \ln Z_m\ge-\sum_{i=1}^n\lambda_i(m)c_i+\E[\ln\omega(\cl Y)\,|\,M=m]+\sum_{i=1}^nL_im_i'\,m_i(\tau_m).
\]
By the concavity of the logarithm, $\ln Z\ge\E\ln Z_M-\E\ln(\Pro_M(M)/\rho(M))$, where $\Pro_M$ is the law of $M$. With $z_i=q_i+p_it_i$, the last term is $\sum_i\E\D(z_i\|b_i)$ by the chain rule, and $\E\lambda_i(M)=\E z_i\ln(b_i/q_i)$. On the other hand, taking logarithms in \eqref{eq:lawY} gives
\[
 \ln Z=B(Y)+\E\ln\omega(\cl Y)-\sum_{i=1}^n\ell_ic_i .
\]
We combine these relations and use $c_i=\E t_i$. The result is
\[
 \sum_{i=1}^n\E\Bigl[\ell_it_i-\D(z_i\|b_i)-c_iz_i\ln\frac{b_i}{q_i}\Bigr]\le B(Y)-\sum_{i=1}^nL_im_i'\,\tm_i .
\]
Here $b_i$ is an arbitrary function of $M_{<i}$ with values in $[q_i,1)$. By \eqref{eq:joint} the event $Y=\varnothing$ has positive probability given $M_{<i}$, and therefore $t_i<1$ and $z_i<1$. Hence the minimum in \eqref{eq:F} is attained at some $b<1$, and with this choice of $b_i$ the left side is $\sum_i\E F_i(c_i,t_i)$. Using \eqref{eq:two} in the other order, we obtain the same inequality with $m_i\tm_i'$ in place of $m_i'\tm_i$. The mean of the two inequalities and \eqref{eq:B} give the assertion.
\end{proof}

For the second inequality let $S_y=\{i:G_i(y)=0\}$ for $y\in\HH$. Let $Y'$ be independent of $(Y,M)$ with the law of $Y$, and let $S=S_{Y'}$. Given $S$, let the random set $T\subseteq S$ contain each $i\in S$ independently with probability $p_i$, and let $T$ and $(Y,M)$ be independent given $S$. We put
\[
 M^*=T\cup(M\sm S),\qquad I^*=\E\,\D\bigl(\mathrm{law}(M^*\,|\,S)\,\big\|\,\mathrm{law}(M)\bigr)\ge0 .
\]
The number $I^*$ is the mean relative entropy of the conditional law of $M^*$ with respect to the law of $M$. It is finite because all sets have positive probability under the law of $M$.

\begin{myprop}\label{prop:B}
$\displaystyle\sum_{i=1}^n\ell_ic_i(1-c_i)+I^*\le\mathcal R.$
\end{myprop}
\begin{proof}
First we fix a set $S\subseteq[n]$. For $b\subseteq[n]\sm S$ let $Q_b$ be the law of $Y$ given $M\sm S=b$. Summing \eqref{eq:joint} over the possible sets $M\cap S$, we find
\begin{equation}\label{eq:Qb}
 \Pro(Y=y,\,M\sm S=b)=\frac{\kappa'(b)}Z\,\tau(y)\,\one_{\mathcal E_b}(y)\prod_{i\in S}q_i^{G_i(y)},\qquad \kappa'(b)=\prod_{i\in b}p_i\prod_{i\notin S\cup b}q_i .
\end{equation}
Therefore $Q_b$ is admissible. Taking logarithms and the mean under $Q_b$, we get
\begin{equation}\label{eq:logQ}
 \ln\frac{Z\,\Pro(M\sm S=b)}{\kappa'(b)}=B(Q_b)+\E_{Q_b}\ln\omega(\cl y)-\sum_{i\in S}\ell_i\,Q_b(G_i=1).
\end{equation}
Let $a\subseteq S$. The set $a\cup b$ has under the law of $M^*$ given $S$ the probability $\Pro(M\sm S=b)\prod_{i\in a}p_i\prod_{i\in S\sm a}q_i$, and $\Pro(M=a\cup b)=\kappa(a\cup b)\,\tau(\mathcal E_a\cap\mathcal E_b)/Z$ by \eqref{eq:joint}. The logarithm of the quotient is
\begin{equation}\label{eq:quot}
 \ln\frac{\Pro(M^*=a\cup b\,|\,S)}{\Pro(M=a\cup b)}=\ln\frac{Z\,\Pro(M\sm S=b)}{\kappa'(b)}-\ln\tau(\mathcal E_a\cap\mathcal E_b).
\end{equation}
We apply Lemma~\ref{lem:two} to $f=\one_{\mathcal E_a}$ and $g=\omega(\cl{\,\cdot\,})\one_{\mathcal E_b}$ with the laws $\tau_a$ and $Q_b$. Since $f(y)g(y)\prod_is_i^{-y_i}=\tau(y)\one_{\mathcal E_a\cap\mathcal E_b}(y)$, this gives
\[
 \ln\tau(\mathcal E_a\cap\mathcal E_b)\ge\E_{Q_b}\ln\omega(\cl y)+\sum_{i=1}^nL_im_i'(\tau_a)\,m_i(Q_b).
\]
With \eqref{eq:logQ} and \eqref{eq:B} the right side of \eqref{eq:quot} is at most
\[
 \sum_{i=1}^nL_i\bigl(1-m_i'(\tau_a)\bigr)m_i(Q_b)-\sum_{i\in S}\ell_i\,Q_b(G_i=1).
\]
Now we take the mean over $a=T$ and $b=M\sm S$, which are independent for fixed $S$. The mean of $m_i(Q_{M\sm S})$ is at most $m_i$ since $A_i$ is concave, and $1-m_i'(\tau_a)\ge0$. Hence
\[
 \D\bigl(\mathrm{law}(M^*\,|\,S)\,\big\|\,\mathrm{law}(M)\bigr)+\sum_{i\in S}\ell_ic_i\le\sum_{i=1}^nL_i\bigl(1-\E[m_i'(\tau_T)\,|\,S]\bigr)m_i .
\]
Finally we take the mean over $S=S_{Y'}$. We have $\Pro(i\in S)=1-c_i$, and $T$ has the law of $M$. The result is
\[
 \sum_{i=1}^n\ell_ic_i(1-c_i)+I^*\le\sum_{i=1}^nL_i(1-\tm_i')m_i ,
\]
and the same inequality holds with $(1-\tm_i)m_i'$ on the right. The mean of the two is the assertion.
\end{proof}

\section{The information term}\label{sec:info}

We bound $I^*$ from below by a sum over the elements. For $0\le t\le1$ let
\[
 \chi_i(t)=h(q_i+p_it)-(1-t)h(q_i),
\]
which is the information that a mark contains about an element that is forced with probability $t$. The function $\chi_i$ is concave with $\chi_i(0)=\chi_i(1)=0$. For $0\le\zeta\le\xi\le1$ let
\[
 \varphi_i(\xi,\zeta)=\chi_i(\zeta)-\xi\,\chi_i(\zeta/\xi)\quad(\xi>0),\qquad\varphi_i(0,0)=0 .
\]
By concavity and $\chi_i(0)=0$ we have $\varphi_i\ge0$. Let $\mu_i$ be the law of $t_i$.

\begin{mylemma}\label{lem:info}
Let $s_i\ge1$ for all $i$. For each $i$ there are independent random variables $t,t'$ with the law $\mu_i$ and a random variable $D$ such that the numbers
\[
 \xi_i=\E\Bigl[\frac{t+t'}2\,\Big|\,D\Bigr],\qquad\zeta_i=\E[t\,t'\,|\,D]
\]
satisfy $\displaystyle I^*\ge\sum_{i=1}^n\E\varphi_i(\xi_i,\zeta_i)$.
\end{mylemma}
\begin{proof}
Let $S'$ and $S''$ be independent with the law of $S_Y$. Since $M$ contains each element of $S_Y$ independently with probability $p_i$, we may assume that, given $S'$ and $S''$, the set $M^*$ contains each $i\in S'\cup S''$ independently with probability $p_i$ and no other element, where $S'$ plays the role of $S$. Fix $i$ and put $D=M^*_{<i}$. By the chain rule, $I^*$ is the sum over $i$ of the means of $\D(\rho\|\sigma)$, where $\rho=\Pro(i\in M^*\,|\,S',D)$ and where $\sigma=\Pro(i\in M\,|\,M_{<i}=D)$ depends only on $D$. Given $D$, the mean of $\D(\rho\|\sigma)$ is at least $h(\E[\rho\,|\,D])-\E[h(\rho)\,|\,D]$, with equality if $\sigma=\E[\rho\,|\,D]$.

If $i\in S'$, then $\rho=p_i$. If $i\notin S'$, then $\rho=p_i(1-\beta)$ with $\beta=\Pro(i\notin S''\,|\,S',D)$. Let $\xi=\Pro(i\notin S'\,|\,D)$ and $\zeta=\Pro(i\notin S'\cup S''\,|\,D)$. Then $\E[\rho\,|\,D]=p_i(1-\zeta)$ and $\E[\one_{\{i\notin S'\}}\beta\,|\,D]=\zeta$. Since $h(p_i(1-t))=\chi_i(t)+(1-t)h(q_i)$, we find
\[
 h(\E[\rho\,|\,D])-\E[h(\rho)\,|\,D]=\chi_i(\zeta)-\E[\one_{\{i\notin S'\}}\chi_i(\beta)\,|\,D]\ge\chi_i(\zeta)-\xi\,\chi_i(\zeta/\xi)=\varphi_i(\xi,\zeta)
\]
by the concavity of $\chi_i$.

It remains to express $\xi$ and $\zeta$ by $\mu_i$. Given $S'$ and $S''$, let $M'$ and $M''$ be independent sets that contain each element of $S'$ and of $S''$, respectively, independently with the probabilities $p_k$. We may construct $D$ from $M'_{<i}$ and $M''_{<i}$ as follows. An element $k$ that lies in exactly one of the two sets belongs to $D$. An element $k$ that lies in both belongs to $D$ with probability $(p_k-q_k)/p_k\ge0$, independently of everything else. All other elements do not belong to $D$. Then an element of $S'\cap S''$ lies in $D$ with probability $2p_kq_k+p_k(p_k-q_k)=p_k$, and an element of exactly one of $S',S''$ with probability $p_k$, as required. Let $t=\Pro(i\notin S'\,|\,M'_{<i})$ and $t'=\Pro(i\notin S''\,|\,M''_{<i})$. These variables are independent and have the law $\mu_i$. Since $D$ depends on $S',S''$ only through $M'_{<i}$ and $M''_{<i}$, and since the construction is symmetric, $\xi=\E[t\,|\,D]=\E[t'\,|\,D]$ and $\zeta=\E[t\,t'\,|\,D]$.
\end{proof}

\section{Reduction to one element}\label{sec:one}

Fix $0\le\lambda\le1$ and $\gamma\ge0$. For $0\le\delta\le1$ let $\alpha=\min\{\gamma,\delta,1-\delta\}$ and
\begin{equation}\label{eq:N}
 N_i(\delta)=(\delta-\alpha)\,A_i\bigl(q_i(1-\delta)\bigr)+\alpha(1-\delta)L_i .
\end{equation}

\begin{mylemma}\label{lem:sum}
Let $s_i\ge1$ for all $i$ and $\delta_i=1-r_i/q_i$. With the notation of Lemma~\ref{lem:info},
\begin{equation}\label{eq:sum}
 \sum_{i=1}^n\Bigl(\lambda\ell_ic_i(1-c_i)+\E\bigl[(1-\lambda)F_i(c_i,t_i)-\gamma\chi_i(t_i)\bigr]+\lambda\,\E\varphi_i(\xi_i,\zeta_i)\Bigr)\le\sum_{i=1}^nN_i(\delta_i).
\end{equation}
\end{mylemma}
\begin{proof}
The mutual information $I(Y;M)$ can be computed in two ways. From the coordinates of $M$ we get $I(Y;M)=\sum_i\E\chi_i(t_i)$, and from the coordinates of $Y$, in the two orders,
\[
 I(Y;M)=B(Y)-\E B(\tau_M)=\sum_iL_i(m_i-\tm_i)=\sum_iL_i(m_i'-\tm_i').
\]
We add Proposition~\ref{prop:A} with the factor $1-\lambda$, Proposition~\ref{prop:B} with the factor $\lambda$ and Lemma~\ref{lem:info}, and subtract $\gamma I(Y;M)$. The left side is that of \eqref{eq:sum}. It remains to show that
\[
 \tfrac12\bigl(m+m'-m\tm'-m'\tm\bigr)-\tfrac\gamma2\bigl(m-\tm+m'-\tm'\bigr)\le(\delta-\alpha)\frac{A(r)}L+\alpha(1-\delta),
\]
where we have dropped the index $i$. The following argument is from~\cite[Section~5]{AguileraS}. The conditional probabilities in $m$ and $\tm$ have the mean $r=q(1-\delta)$. By \eqref{eq:chord} and concavity, $1-\delta\le\tm\le m\le A(r)/L$, and the same holds for $m'$ and $\tm'$. The left side does not decrease if $\gamma$ is replaced by $\alpha\le\gamma$. After that, the coefficient of $\tm$ is $\frac12(\alpha-m')\le0$ since $\alpha\le1-\delta\le m'$, and the same holds for $\tm'$. Hence we may replace $\tm$ and $\tm'$ by $1-\delta$, and obtain $\frac12(m+m')(\delta-\alpha)+\alpha(1-\delta)$. Since $\alpha\le\delta$, the assertion follows.
\end{proof}

From now on let
\[
 s_0=\tfrac{2789}{2000}=1.3945,\qquad\lambda=\tfrac25,\qquad\gamma=\tfrac{273}{2000}.
\]

\begin{mylemma}\label{lem:scalar}
Let $s\ge s_0$, $0<c<1$ and $0\le\delta\le\min\{sc,1-c\}$. Let $t,t'$ be independent random variables with the same law on $[0,1]$ and mean $c$, let $D$ be a random variable, $\xi=\E[(t+t')/2\,|\,D]$ and $\zeta=\E[t\,t'\,|\,D]$. Then, with the functions that belong to $s$,
\begin{equation}\label{eq:scalar}
 \lambda\ell c(1-c)+\E\bigl[(1-\lambda)F(c,t)-\gamma\chi(t)\bigr]+\lambda\,\E\varphi(\xi,\zeta)>N(\delta).
\end{equation}
\end{mylemma}

The proof of Lemma~\ref{lem:scalar} is the subject of Section~\ref{sec:cert}.

\begin{proof}[Proof of Theorem~\ref{thm:dual}]
Suppose that $\Pro(i\in X)\ge q_i$ for all $i\in[n]$. By \eqref{eq:mrc}, $r_i\ge q_i-p_ic_i$ and $r_i\ge q_ic_i$, and $r_i\le q_i$ because the law of $Y$ is admissible. Hence $0\le\delta_i\le\min\{s_ic_i,1-c_i\}$. By Lemma~\ref{lem:scalar}, each $i$ with $c_i>0$ contributes more to the left side of \eqref{eq:sum} than to the right side. If $c_i=0$, then $\delta_i=0$ and $t_i=0$ almost surely, and both contributions are $0$. Therefore \eqref{eq:sum} implies $c_i=\delta_i=0$ for all $i$.

Since each $y\in\HH$ has positive probability, all $G_i$ vanish on $\HH$. Hence $\cl y=y$ for $y\in\HH$ and $\K=\HH$. Moreover $\Pro(Y_i=1\,|\,Y_{<i})\le q_i$ has the mean $r_i=q_i$, and is therefore constant. It follows that the coordinates of $Y$ are independent and $\Pro(Y=y)$ is proportional to $\prod_is_i^{-y_i}$ on all subsets of $[n]$. By \eqref{eq:lawY} the family $\K=\HH$ consists of all subsets, and $\omega$ is constant.
\end{proof}

\section{The inequality for one element}\label{sec:cert}

In this section we prove Lemma~\ref{lem:scalar}. We write $F_s,\chi_s,\varphi_s,N_s$ for the functions that belong to the weight $s$.

\paragraph{Monotonicity.} For fixed arguments in the ranges of Lemma~\ref{lem:scalar}, the function $(1-\lambda)F_s(c,t)-\gamma\chi_s(t)$ increases with $s$ and decreases with $c$, and $N_s(\delta)$ decreases with $s$, in the weak sense. The constant $\gamma$ of~\cite{AguileraS} is $\frac7{50}$, but the arguments in \cite[Sections~6 and~7]{AguileraS} are valid for all $\gamma$ in $[0,1)$. We use the first of them with $\gamma'=\gamma/(1-\lambda)$ in place of $\gamma$, and the one for $N_s$ with our $\gamma$. Also $\varphi_s(\xi,\zeta)$ increases with $s$. Indeed, a computation gives
\[
 \frac{\partial\chi_s(t)}{\partial p}=(1-t)\ln\Bigl(1+\frac t{q(1-t)}\Bigr)=:k(t),
\]
which is a concave function of $t$ with $k(0)=0$. Hence the derivative $k(\zeta)-\xi\,k(\zeta/\xi)$ of $\varphi_s(\xi,\zeta)$ is nonnegative.

\paragraph{The boundary of the parameter range.} The function $F_s(c,\cdot)$ is concave with the values $0$ and $\ell(1-c)$ at $t=0$ and $t=1$, and $F_s\ge\chi_s$ \cite[Section~6]{AguileraS}. Since $\varphi_s\ge0$ and $\lambda+\gamma\le1$, the left side of \eqref{eq:scalar} is at least
\begin{equation}\label{eq:simple}
 \lambda\ell c(1-c)+(1-\lambda-\gamma)\,\E F_s(c,t)\ge(1-\gamma)\,\ell c(1-c).
\end{equation}
By the argument in~\cite[Section~7]{AguileraS}, the right side of \eqref{eq:simple} is larger than $N_s(\delta)$ if $s\ge3$, if $c\ge\frac34$, or if $c\le\frac1{25}$ and $s\le3$. The argument uses the inequalities
\[
 (1-\gamma)\ln4>4\ln\tfrac43,\qquad\tfrac34(1-\gamma)\ell>L,\qquad\tfrac3{25}<\gamma,\qquad(1-\gamma)\ell>s_0L,\qquad(1-\gamma)s_0>1,
\]
where $\ell$ and $L$ belong to $s_0$, and these hold for our constants. There remains the rectangle $[s_0,3]\times[\frac1{25},\frac34]$ for $(s,c)$.

\paragraph{A sufficient condition on a box.} In this section $s_1,s_2,c_1,c_2$ are the ends of two intervals. Let $[s_1,s_2]\times[c_1,c_2]$ be a box in the rectangle. Then $\delta\le\delta^*:=\min\{s_2c_2,\,1-c_1,\,s_2/(1+s_2)\}\le\frac34$, and $N_s(\delta)\le N^*:=\max_{\delta\le\delta^*}N_{s_1}(\delta)$. Let $\Delta$ be the triangle with the vertices $(0,0)$, $(\frac12,0)$ and $(1,1)$. For $t,t'\in[0,1]$ the point $(\frac{t+t'}2,tt')$ lies in $\Delta$, and therefore $(\xi,\zeta)\in\Delta$. A function on $[0,1]^2$ of the form $\sum_r\varrho_r\psi_r(t)\psi_r(t')$ with $\varrho_r\ge0$ has a nonnegative mean if $t,t'$ are independent with the same law. We use such functions, and functions whose mean vanishes because $\E t=c$.

\begin{mylemma}\label{lem:box}
Let $\widehat\chi\ge0$ be a concave function on $[0,1]$, and let $0\le\theta_1<\theta_2$. All functions of $t$ below are bounded and measurable. Let $C$ be the minimum of finitely many affine functions with $C\le\varphi_{s_0}$ on $\Delta$. Let $g$ be a function with $g(t)\ge\gamma\chi_{s_1}(t)-(1-\lambda)F_{s_1}(c_2,t)$ for $0\le t\le1$. Suppose that there are real numbers $\mu,\beta$, numbers $\eta_0,\eta_1,\eta_2,\varrho_1,\dots,\varrho_R\ge0$ and functions $f,f^*,\psi_1,\dots,\psi_R$ on $[0,1]$ such that for all $t,t'\in[0,1]$, $c\in\{c_1,c_2\}$ and $\theta\in\{\theta_1,\theta_2\}$
\begin{align}\label{eq:kernel}
 &\frac1\lambda\Bigl(\mu+\beta\,\frac{t+t'}2+\frac{g(t)+g(t')}2\Bigr)+(t-c)f(t')+(t'-c)f(t)+\sum_{r=1}^R\varrho_r\psi_r(t)\psi_r(t')\notag\\
 &\quad+(\widehat\chi(t)-\theta)f^*(t')+(\widehat\chi(t')-\theta)f^*(t)+\eta_1\Bigl(\frac{\widehat\chi(t)+\widehat\chi(t')}2-\theta_1\Bigr)+\eta_2\Bigl(\theta_2-\frac{\widehat\chi(t)+\widehat\chi(t')}2\Bigr)\\
 &\quad-\frac{\eta_0}2\Bigl((\widehat\chi(t)-\theta_1)(\widehat\chi(t')-\theta_2)+(\widehat\chi(t')-\theta_1)(\widehat\chi(t)-\theta_2)\Bigr)\;\le\;C\Bigl(\frac{t+t'}2,\,tt'\Bigr).\notag
\end{align}
If $\mu+\beta c+\lambda\ell_{s_1}c(1-c)>N^*$ for $c\in\{c_1,c_2\}$, then \eqref{eq:scalar} holds for all $(s,c)$ in the box and all $t,t'$ with $\theta_1\le\E\widehat\chi(t)\le\theta_2$.
\end{mylemma}
\begin{proof}
The left side of \eqref{eq:kernel} is affine in $c$ and in $\theta$. Hence \eqref{eq:kernel} holds for the mean $c$ of $t$ and for $\theta=\E\widehat\chi(t)$. We take the mean over the independent variables $t,t'$. The terms with $f$ and $f^*$ have mean $0$, the terms with $\varrho_r$, $\eta_1$ and $\eta_2$ have a nonnegative mean, and the term with $\eta_0$ has the mean $-\eta_0(\theta-\theta_1)(\theta-\theta_2)\ge0$. Since $C$ is concave, Jensen's inequality given $D$ yields
\[
 \mu+\beta c+\E g(t)\le\lambda\,\E\,C\Bigl(\frac{t+t'}2,tt'\Bigr)\le\lambda\,\E\,C(\xi,\zeta)\le\lambda\,\E\varphi_{s_0}(\xi,\zeta)\le\lambda\,\E\varphi_s(\xi,\zeta).
\]
By the choice of $g$ and by monotonicity, $-\E g(t)\le\E[(1-\lambda)F_s(c,t)-\gamma\chi_s(t)]$. Therefore the left side of \eqref{eq:scalar} is at least $\mu+\beta c+\lambda\ell_{s_1}c(1-c)$. This function of $c$ is concave, and it exceeds $N^*$ at $c_1$ and $c_2$.
\end{proof}

\paragraph{Reduction to finitely many comparisons.} We use a fixed mesh $0=a_0<a_1<\dots<a_{27}=1$ of rational numbers, and we choose $\widehat\chi$, $g$, $f$, $f^*$ and the $\psi_r$ linear between neighboring mesh points. On a cell $[a_j,a_{j+1}]\times[a_k,a_{k+1}]$ the left side of \eqref{eq:kernel} is then affine in $t$ and in $t'$. The same holds for each of the affine functions whose minimum is $C$, evaluated at $(\frac{t+t'}2,tt')$. Therefore \eqref{eq:kernel} holds for all $t,t'$ if it holds at the mesh points.

The function $g$ is obtained from the following fact, which is proved in \cite[Section~6]{AguileraS}. The function $F_{s_1}(c_2,t)-\gamma'\chi_{s_1}(t)$ is concave up to an explicit point and convex after it. On an interval of concavity the chord is a lower bound, and on an interval of convexity the tangent at the midpoint. On the interval that contains the explicit point we use the chord for $F$ and the tangent for $\chi$. If two neighboring intervals give different values at a mesh point, we take the larger value of $g$. The number $N^*$ is bounded from above by a tangent, because $N_{s_1}$ is increasing on $[0,\gamma]$ and concave on $[\gamma,1-\gamma]$, and $\delta^*\le1-\gamma$.

To prove $C\le\varphi_{s_0}$ on $\Delta$, we divide $\Delta$ into triangles. On a triangle, $\chi_{s_0}(\zeta)$ is at least its chord between the smallest and the largest value of $\zeta$, and $\xi\chi_{s_0}(\zeta/\xi)$ is a concave and homogeneous function, which is at most its tangent plane at the barycenter. This gives an affine lower bound for $\varphi_{s_0}$ on the triangle. It is enough that one of the affine functions in $C$ lies below this bound at the three vertices. Otherwise the triangle is divided.

\paragraph{The certificate.} The rectangle $[s_0,3]\times[\frac1{25},\frac34]$ is covered by $3160$ boxes. For $129$ of them the bound \eqref{eq:simple} suffices, in the form $(1-\gamma)\ell_{s_1}e>N^*$ with $e=\min\{c_1(1-c_1),c_2(1-c_2)\}$. For $414$ boxes we use $\varphi_s\ge0$ and $\E W(t)\ge c\min_{0<t\le1}W(t)/t$ for $W=(1-\lambda)F_{s_1}(c_2,\cdot)-\gamma\chi_{s_1}$, as in~\cite[Section~6]{AguileraS}. If $\kappa>0$ is a lower bound for the last minimum, the condition is $\lambda\ell_{s_1}e+c_1\kappa>N^*$. For $338$ boxes we use Lemma~\ref{lem:box} without the terms that contain $\widehat\chi$, and without a condition on $\E\widehat\chi(t)$. For the remaining $2279$ boxes, which lie in $s\le1.4447$ and $0.2202\le c\le0.4394$, we have $0\le\E\widehat\chi(t)\le\widehat\chi(c)$ by Jensen's inequality. The interval from $0$ to the maximum of $\widehat\chi$ on $[c_1,c_2]$ is divided into intervals $[\theta_1,\theta_2]$, and Lemma~\ref{lem:box} is applied to each of them. In total there are $13\,532$ inequalities of the form \eqref{eq:kernel}, and each is checked at all pairs of mesh points. They use $15$ functions $C$, for which $20\,654$ triangles are checked.

The data of the certificate are rational numbers. They were found by numerical optimization, but the verification does not depend on how they were found. All comparisons are made between rational numbers. Logarithms are replaced by rational lower and upper bounds, which are obtained from the series of $\ln\frac{1+z}{1-z}$ with an explicit bound for the remainder. All inequalities of this section, including the boundary conditions and the covering of the rectangle, were verified in this way. The certificate and its verification are available at \url{https://github.com/bogdan27182/ucs-3}. This completes the proof of Lemma~\ref{lem:scalar}.\qed

\section{Remarks}\label{sec:remarks}

\paragraph{The role of the two inequalities.} With $\lambda=0$, inequality \eqref{eq:sum} is the inequality used in~\cite{AguileraS}. It does not suffice for weights below $1.405$. There are two conditions on $\gamma$. For $c\to0$ and $\delta=sc$ the comparison requires $\gamma\le1-sL/\ell$, and near $c=0.39$, $\delta=0.55$ it requires a larger value. Proposition~\ref{prop:B} improves the second case and leaves the first unchanged, because both propositions have the same right side and the same behavior for $c\to0$.

\paragraph{Limits of the method.} For laws with $t\in\{0,1\}$ we have $F(c,1)=\ell(1-c)$ and $\chi(t)=0$, and $\varphi$ vanishes at the points $(\frac{t+t'}2,tt')$ that occur. In this case the left side of \eqref{eq:scalar} can be as small as $\ell c(1-c)$ for every $\lambda$. For weights below $1.389$ this is smaller than $N(\delta)$ for suitable $c$ and $\delta$ and for all $\gamma$ that satisfy the condition for $c\to0$. Therefore Lemma~\ref{lem:scalar} cannot hold for $s<1.389$ with any choice of $\lambda$ and $\gamma$. It does not use the special form of $D$ in the proof of Lemma~\ref{lem:info}.

\paragraph{Lean formalization.}
A formalization in Lean~4 with Mathlib is available in the same repository. It covers Theorem~\ref{thm:main} with the case of equality, and the fact that the factor $x_a/(1+x_a)$ is attained. No part of the proof is assumed. The formal proof follows Sections~\ref{sec:dual}--\ref{sec:one}. For Lemma~\ref{lem:scalar} it uses the constants of this paper and a version of Lemma~\ref{lem:box}, but a different certificate. The bounds for $F_s$ come from a family of functions that are concave in $t$ and affine in $c$, and the part of the parameter range that is not covered by \eqref{eq:simple} is divided into $545$ boxes. The numerical comparisons are made in integer arithmetic. The remarks in this section are not formalized.

\paragraph{Use of generative AI.}
We used generative AI systems to find and review the proof, to write the programs and the Lean formalization, and to prepare the manuscript. We directed the search and take full responsibility for the manuscript.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{\refname}
\bibliographystyle{amsplain}
\bibliography{biblio}

@misc{Aguilera,
  author={Aguilera, Andres},
  title={Biased sampling and products of frequencies in intersection-closed families},
  year={2026},
  note={\href{https://doi.org/10.5281/zenodo.25533525}{doi:10.5281/zenodo.25533525}}
}

@misc{Phan,
  author={Phan, Veronica},
  title={Blow-up trick in combinatorics},
  year={2026},
  note={\href{https://arxiv.org/abs/2605.06725}{arXiv:2605.06725}}
}

@misc{ShaoZhou,
  author={Shao, {Weizhi} and Zhou, {Yuxuan}},
  title={A frequency bound above 0.406325 for union-closed families},
  year={2026},
  note={\href{https://aixiv.online/abs/2612.12748}{aiXiv:2612.12748v1}}
}

@misc{BS,
  author={Bruhn, Henning and Schaudt, Oliver},
  title={The journey of the union-closed sets conjecture},
  year={2013},
  note={\href{https://arxiv.org/abs/1309.3297}{arXiv:1309.3297}}
}

@misc{Gilmer,
  author={Gilmer, Justin},
  title={A constant lower bound for the union-closed sets conjecture},
  year={2022},
  note={\href{https://arxiv.org/abs/2211.09055}{arXiv:2211.09055}}
}

@misc{AguileraS,
  author={{Aguilera}, Andres},
  title={Sharp element frequencies in union-closed families with weights at least 1.41},
  year={2027},
  note={\href{https://hexagonmath.org/abs/2701.00290}{Hexagon:2701.00290v1}}
}

@misc{DumitruW,
  author={Dumitru, {Bogdan}},
  title={A sharp frequency bound for weighted union-closed families},
  year={2026},
  note={\href{https://hexagonmath.org/abs/2612.13204}{Hexagon:2612.13204v1}}
}
\authoraddresses
\end{document}